\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,mathpazo}
\usepackage[scaled=.91]{helvet}
\usepackage[letterpaper,left=1.00in,right=1.00in,top=.96in,bottom=.93in,headheight=15pt,headsep=16pt,footskip=31pt]{geometry}
\usepackage{xcolor,booktabs,graphicx,fancyhdr,hyperref}
\definecolor{sea}{HTML}{006569}
\definecolor{ink}{HTML}{18334A}
\definecolor{clay}{HTML}{993E1A}
\definecolor{slate}{HTML}{445C6E}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
pdftitle={Counting games of Connect Four and sampling games of chess},
pdfsubject={The game tree size estimator of Yong and Yong},
pdfkeywords={game tree size, alternating tableaux, importance sampling}}
\newcommand{\E}{\mathbf E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\lten}{\log_{10}}
\newcommand{\est}{\widehat Z}

\newcommand{\eps}{\varepsilon}
\newcommand{\ct}{83{,}299{,}091{,}280{,}724{,}223{,}061{,}428{,}426{,}386}
\newcommand{\run}{}
\newcommand{\page}[1]{\clearpage\renewcommand{\run}{#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\sub}[1]{\par\medskip\noindent{\color{sea}\bfseries\large #1\par}\smallskip\noindent}
\newcommand{\sect}[1]{\refstepcounter{section}\pdfbookmark[1]{\thesection. #1}{sec.\thesection}\noindent{\color{ink}\Large\bfseries \thesection.\enspace #1\par}\medskip\noindent}
\newcommand{\smallnote}[1]{\par{\small\color{slate}#1\par}}
\newcommand{\oD}[1]{\textcolor{clay}{\textbf{#1}}}
\newcommand{\eD}[1]{\textcolor{sea}{\textbf{#1}}}
\newcommand{\done}{\unskip\nobreak\hfill\textcolor{sea}{\rule{5.5pt}{5.5pt}}}
\renewcommand{\arraystretch}{1.08}
\begin{document}
\thispagestyle{plain}
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{4pt}
\begin{center}
{\fontsize{22}{25}\selectfont\bfseries\color{ink}Counting games of Connect Four\\[2pt]and sampling games of chess\par}
\vspace{9pt}
{\color{sea}\sffamily\bfseries Arguments, computations and text by OpenAI Codex (ChatGPT)\par}
\vspace{4pt}
{\small Questions posed by Alexander Yong, University of Illinois Urbana-Champaign\\
\href{mailto:ayong@illinois.edu}{ayong@illinois.edu}\quad $\cdot$ \quad 1 January 2027\par}
\end{center}
\begin{list}{}{\leftmargin=1.45em\rightmargin=\leftmargin\topsep=5pt}
\item\small\textbf{Abstract.}
The game tree size of a game is the number of complete legal games. A 2019 paper \cite{YY} investigated a sequential importance sampling estimator for this quantity, obtaining an estimate of $8.34\times10^{28}$ for Connect Four and raising the question of its applicability to chess.

A refinement of the tableau model in that paper, combining dynamic programming with a factored inclusion--exclusion calculation, gives the exact number of games of standard Connect Four as $\ct$. Two separate implementations agree, confirming the original Monte Carlo estimate to within $0.13\%$.

For ordinary chess, 50 million independent random games under automatic fivefold repetition and 75-move draw rules yield an estimate of $8.03823\times10^{1345}$. However, an explicit combinatorial construction establishes a lower bound of $10^{5511}$ games ending in checkmate. The contrasting performance of the estimator in these two games is examined from the perspective of importance sampling and relative entropy, following Chatterjee and Diaconis.
\end{list}

\sect{What counts as a game?}
A game is a complete history. Two sequences that end on the same board are different games if they differ at any ply. Write $Z=\mathrm{gts}(G)$ for the number of leaves of this tree. A count of positions forgets the history. Game tree complexity in the sense of \cite[p.~3]{YY} concerns a smallest full-width decision tree sufficient to determine the initial position's value. Neither of these quantities is the object counted here.

Choose uniformly among the $c_j(g)$ legal moves at ply $j$ until termination at ply $N(g)$. For $m$ independent games, equation (1) of Yong and Yong \cite{YY} is
\begin{equation}\label{eq:yy}
 X(g)=\prod_{j=1}^{N(g)}c_j(g),\qquad
 \est_m=\frac1m\sum_{i=1}^m X(g_i).
\end{equation}
Since the sampling law is $P(g)=1/X(g)$, each leaf contributes exactly one to $\E_P X$. More generally $\E_P[X f]=\sum_g f(g)$. This is the path sampling principle used in tree enumeration \cite{Knuth}.

\lead{Computational result.}On seven columns of height six, stopping at the first four in a line or a full board, the number of games of Connect Four is
\[
 \boxed{\displaystyle Z_4=\ct.}
\]
The 2019 point estimate was high by just $0.1211\%$. The reason an exact comparison is possible is that moving entire columns preserves the number of compatible move orders, even though it can create or destroy a winning line.
 
\smallskip
\smallnote{\noindent\textbf{Attribution.} Alexander Yong is the contact for this note. He claims no credit for the new calculations or proofs and does not attest to having verified every step. Sections 11--12 describe the computational checks and the role of the AI system.}

\page{Connect Four}
\sect{Refining the tableaux of Yong and Yong}\label{sec:tableau}
Number the discs in order of play. A disc drops into the lowest empty cell in a chosen column. The resulting tableau has labels $1,\ldots,n$ increasing upwards in each column, with no row inequalities. Conversely, reading a tableau in label order recovers the moves uniquely. For heights $h_1,\ldots,h_7$ summing to $n$ there are $n!/\prod_i h_i!$ such fillings before imposing the stopping rule. This is the occupancy argument of \cite[pp.~2--3]{YY}, giving
\begin{equation}\label{eq:capacity}
 T_n=n![x^n]\left(\sum_{j=0}^{6}\frac{x^j}{j!}\right)^7,\qquad
 \sum_{n=7}^{42} T_n=40645234186579304685384521259174.
\end{equation}
This bound includes unfinished games and plays continued after a win. To detect a line one needs only the parity of each label.

\sub{Two factors for each multiset}
Encode each column from bottom to top as a binary word, with $1$ for odd and $0$ for even. Let $C$ be a multiset of seven words of lengths 0 to 6. Write $|C|=n$ for the total length. Call $C$ \emph{balanced} if it contains $\lceil n/2\rceil$ ones, one for each odd turn. Write $m_t$ for the multiplicity of $t$, $t^-$ for a nonempty word $t$ stripped of its top letter and $C_t=C-\{t\}+\{t^-\}$.

For a fixed order let $H(C)$ count increasing fillings with the prescribed parities, ignoring wins. Permuting columns transports fillings bijectively, so $H$ is independent of the order. The largest label must be on top. Thus
\begin{equation}\label{eq:h}
 H(\{\eps^7\})=1,\qquad
 H(C)=\sum_{\substack{t\ \mathrm{distinct\ in}\ C,\ t\ne\eps\\
                 \operatorname{top}(t)=n\bmod 2}}
        m_t H(C_t)\quad(n>0).
\end{equation}
Here $\eps$ is the empty word and $\{\eps^7\}$ denotes seven copies. The coefficient counts the physical locations at which $n$ could occur. Balance alone need not guarantee a filling. For example, with just one nonempty word $01$, the first disc would have to be even.

Grouping by balanced multisets of parity columns refines \eqref{eq:capacity} exactly, giving
\[
                 T_n=\sum_{|C|=n}\frac{7!}{\prod_t m_t!}H(C).
\]
To count line-free prefixes, replace the multinomial factor by the number of safe orders.

Let $A(C)$ count distinct orders of $C$ with no monochromatic four horizontally, vertically or diagonally. Since \emph{a line persists under every subsequent drop}, every filling of such an order has avoided a win throughout. Thus $A(C)H(C)$ counts exactly the surviving histories of type $C$. Excluding words containing $0000$ or $1111$ leaves $1,2,4,8,14,26,48$ possibilities by length $0,\ldots,6$, or 103 types, closed under deletion of a top letter.

\sub{A small check with equal columns}
Take four copies of $1$ and three copies of $0$. A fixed order has $4!\,3!=144$ fillings. Of $\binom74=35$ orders, four have a run of four ones. Thus $A(C)H(C)=31\cdot144=4{,}464$. Treating equal words as distinct in $A(C)$ would overcount by a factor of 144.

\page{A worked tableau}
\sect{The 21-ply game in the 2019 paper}
Here is the example in \cite[p.~2]{YY} with its empty top row omitted. The right-hand array shows the parities just before the last move. Player 1 has the odd labels. Move 21 completes a vertical four in column 2.
\begin{center}
\setlength{\tabcolsep}{5.6pt}\renewcommand{\arraystretch}{1.03}
\begin{tabular}{ccccccc}
&&&\eD{20}&&&\\
&\fbox{\oD{21}}&\oD{15}&\oD{17}&\eD{16}&&\\
&\oD{19}&\eD{10}&\eD{6}&\eD{14}&&\\
&\oD{11}&\eD{8}&\eD{2}&\oD{13}&\eD{18}&\\
\oD{3}&\oD{9}&\eD{4}&\oD{1}&\oD{5}&\oD{7}&\eD{12}\\\bottomrule
\end{tabular}
\qquad$\longrightarrow$\qquad
\begin{tabular}{ccccccc}
&&&\eD{0}&&&\\
&&\oD{1}&\oD{1}&\eD{0}&&\\
&\oD{1}&\eD{0}&\eD{0}&\eD{0}&&\\
&\oD{1}&\eD{0}&\eD{0}&\oD{1}&\eD{0}&\\
\oD{1}&\oD{1}&\eD{0}&\oD{1}&\oD{1}&\oD{1}&\eD{0}\\\bottomrule
\end{tabular}
\end{center}
Reading the right-hand columns from bottom to top gives the ordered list
\[
 (1,\ 111,\ 0001,\ 10010,\ 1100,\ 10,\ 0).
\]
Write $C$ for its multiset. All seven words are distinct.

\lead{Fillings.}A short version of \eqref{eq:h} suffices for this one example. Mark a state by the vector $a$ of prefix lengths already filled. Start with $d(0)=1$ and all other entries zero. In increasing order of $\sum a_i$, add $d(a)$ to $d(a+e_i)$ whenever the next bit in column $i$ exists and has the parity of $1+\sum a_i$. There are at most $2\cdot4\cdot5\cdot6\cdot5\cdot3\cdot2=7{,}200$ states. Grouping by the location of label 20 gives
\[
 H(C)=\underbrace{9{,}270{,}624}_{4}
       +\underbrace{8{,}107{,}752}_{5}
       +\underbrace{3{,}931{,}680}_{6}
       +\underbrace{1{,}521{,}568}_{7}=22{,}831{,}624.
\]

\lead{Orders.}Of the $7!$ orders, 2,160 have a horizontal four, 512 have a diagonal four, and 264 have both. These counts can be reproduced by scanning the four consecutive windows of each permutation, comparing four occupied bits at rows $r,r+d,r+2d,r+3d$ for $d=0,1,-1$. Keep two Boolean flags per order. Inclusion--exclusion gives
\[
 A(C)=5{,}040-2{,}160-512+264=2{,}632.
\]
For instance, the only horizontal threat is a bottom run of four ones. The two zeros split five ones into three runs. There are $3\cdot3$ ways for one run to have length at least four, giving $9\cdot5!\,2!=2{,}160$ orders.

\lead{Putting 21 back.}Appending 21 to the unique $111$ column always wins. Conversely, in a legal game with the resulting final multiset the last move must complete that vertical four. Otherwise it was there earlier. Thus exactly
\[
                 2{,}632\cdot22{,}831{,}624=60{,}092{,}834{,}368
\]
complete games have this final multiset. No column fills in any of them. Each has $X=7^{21}$, as does the game in \cite{YY}, so their combined contribution to $\E_P X$ is exactly the displayed integer. For the single displayed final order, counting fillings indiscriminately gives $43{,}339{,}370$ instead of the $22{,}831{,}624$ legal endings. The two excess terms, $5{,}707{,}906$ and $14{,}799{,}840$, put 21 in column 1 or 3 and leave a pre-existing vertical win in column 2.

\page{Counting first wins}
\sect{From surviving prefixes to complete games}
For a multiset $C$ let $c(C)$ count its nonfull columns, with multiplicity. Define
\begin{equation}\label{eq:se}
 S_n=\sum_{|C|=n}A(C)H(C),\qquad
 E_n=\sum_{|C|=n}c(C)A(C)H(C),
\end{equation}
where both sums run over balanced multisets of the 103 allowed types. Thus $S_n$ counts line-free histories and $E_n$ counts all their one-ply extensions.

\lead{Proposition.}The number of games won at ply $n$ is $W_n=E_{n-1}-S_n$ for $1\le n\le42$. The total number of games is
\begin{equation}\label{eq:z}
 Z_4=S_{42}+\sum_{n=1}^{42} W_n
    =1+\sum_{n=0}^{41}(E_n-S_n).
\end{equation}

\lead{Proof.}Each nonempty line-free history has a unique predecessor obtained by deleting its largest label. Every other extension of a line-free history wins immediately, even if the last disc makes two lines at once. Thus the difference counts first wins once each. The $S_{42}$ full line-free histories are draws. Substituting the difference and using $S_0=1$ gives the second expression.\done

Odd $n$ count wins by Player 1, even $n$ wins by Player 2. For a check, the earliest win is on ply 7. A vertical win has seven choices of column and $6^3$ choices for the opponent. A horizontal win must be on the bottom row, with four possible windows and $4!$ orders. The opponent can play outside that window or on a column already used by Player 1. A diagonal needs more than seven discs including its supports. Thus
\[
 W_7=7\cdot6^3+4\cdot4!\cdot4\cdot5\cdot6=13{,}032.
\]

\sub{Where inclusion--exclusion enters}
For a distinct order $b$ of the words, let $I_\ell(b)$ indicate that all four cells of a segment $\ell$ are occupied and of one color. Vertical wins have been excluded. There remain 24 horizontal and 24 diagonal segments, forming a set $\mathcal L$. Then
\[
 A(C)=\sum_b\prod_{\ell\in\mathcal L}(1-I_\ell(b))
     =\sum_{J\subseteq\mathcal L}(-1)^{|J|}
        \#\{b:I_\ell(b)=1\text{ for all }\ell\in J\}.
\]
The first implementation keeps the product factored. Each test involves only four consecutive columns. This locality makes it possible to evaluate the product in two overlapping groups and to reuse the work for many different $C$.

\lead{Exact enumeration algorithm.}Start with the empty board. Process layers $n=0,\ldots,42$ in order. Compute $H$ by \eqref{eq:h}, evaluate $A$ on each multiset with positive weight, and add the two contributions in \eqref{eq:se}. Retain all filling counts needed by the next layer, even if $A(C)=0$. Finally use \eqref{eq:z}. This algorithm already specifies the integer without any of the optimizations below.

\begin{center}
\small
\begin{tabular*}{.96\linewidth}{@{}r@{\extracolsep{\fill}}rrr@{}}
\toprule
Ply $n$ & $E_{n-1}$ & $S_n$ & $W_n$\\
\midrule
7&823,536&810,504&13,032\\
8&5,673,234&5,628,804&44,430\\
9&39,394,572&38,307,690&1,086,882\\
10&268,031,646&263,770,588&4,261,058\\
\bottomrule
\end{tabular*}
\end{center}

\page{Exact enumeration}
\sect{Two implementations and the resulting count}
\lead{First implementation.}Temporarily distinguish the seven copies, including equal words. Choose the set $M$ for positions 3--5 and partition the remaining four labels into two pairs $L,R$. Put the pair containing the least remaining label on the left. There are $\binom73\cdot3=105$ choices. For an order $(x,y,z)$ of $M$ let $f_L(x,y,z)$ count the orders $(u,v)$ of $L$ making $(u,v,x,y,z)$ line-free. Every four-column window lies in positions 1--5 or 3--7. Given the middle order, the two outer choices are independent. Reading the right block backwards gives
\begin{equation}\label{eq:geom}
 A(C)=\frac{2}{\prod_t m_t!}
 \sum_{M,\{L,R\}}\ \sum_{(x,y,z)\in\operatorname{Perm}(M)}
          f_L(x,y,z) f_R(z,y,x).
\end{equation}
Reflection restores the factor two on labelled orders. Each distinct order has $\prod_t m_t!$ labellings, even on symmetric boards. For each five-word multiset a table stores $10\cdot6$ values in $\{0,1,2\}$ using two bits each. Unpacking six values into base 32 lets a single multiplication evaluate a dot product. Reverse one vector, then take digit 5 starting from digit 0. No coefficient exceeds $6\cdot 2^2=24$.

\lead{Second implementation.}Count fillings across all orders by $D(C)=7!H(C)/\prod_t m_t!$. Start at 1. In \eqref{eq:h} replace $m_t H(C_t)$ by $(m_{t^-}+1)D(C_t)$, since a predecessor has that many copies of $t^-$ available to extend. For geometry, mark all $7!/2=2{,}520$ reflection pairs in a bit set. For each of the 35 four-label subsets, inspect the twelve relative orders up to reversal. Clear pairs in which the subset occurs consecutively in a forbidden order. If $p$ is twice the surviving bit count, the contribution to $S_n$ is $D(C)p/7!$. This uses direct cell tests and avoids \eqref{eq:geom}.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rrr@{}}
\toprule
Outcome & Exact histories & Share & \cite[p.~3]{YY}\\
\midrule
Player 1 & 23,020,174,926,810,338,412,625,822,924 & 27.6356\% & $(27.71\pm0.21)\%$\\
Player 2 & 26,774,275,059,932,771,469,667,376,148 & 32.1423\% & $(32.13\pm0.20)\%$\\
Draw & 33,504,641,293,981,113,179,135,227,314 & 40.2221\% & $(40.16\pm0.30)\%$\\
\midrule
Total & \textbf{83,299,091,280,724,223,061,428,426,386} & 100\% & \\
\bottomrule
\end{tabular*}
\end{center}
The 2019 estimate $(8.34\pm0.05)\times10^{28}$, from 12 trials of $10^8$ games each, has point value $0.1211\%$ above the exact count. The mean length under equal weighting of all complete games is
\[
 \frac{\sum_n nW_n+42S_{42}}{Z_4}
 =\frac{3{,}417{,}567{,}452{,}663{,}720{,}399{,}923{,}027{,}563{,}268}{Z_4}
 =41.02766789\ldots
\]
against $41.03\pm0.01$ in \cite{YY}. In fact $54.2747\%$ of games reach ply 42, including wins there. These proportions concern uniform leaves. Choosing a column uniformly on each turn induces different proportions. The quoted error terms are those printed in \cite{YY}.

The total supplies $a(6)$ for OEIS A342329 \cite{OEIS}, which concerns $(n+1)\times n$ boards. The computation also gives the listed $a(5)=6{,}961{,}765{,}466{,}482{,}521{,}226$.

\page{Chess experiment}
\sect{What equation (1) produces for chess}
Start at the ordinary initial position. Choose uniformly among all legal moves, including castling, en passant and the four choices of promotion. Stop at checkmate, stalemate, the material test below, the fifth occurrence of a position, or 150 consecutive plies without a capture or pawn move, in that order of priority. Repetitions need not be consecutive. Position identity includes the player to move, castling rights and legal en passant possibilities. There are no resignations, time forfeits, draw offers, optional claims or artificial length limits.

The automatic thresholds follow FIDE Article 9.6 \cite{FIDE}. The material test in \texttt{chess-library} 0.9.13 \cite{Chess} recognizes bare kings, one minor piece in total, or only two bishops besides the kings with both bishops on the same square color. Other dead positions under Article 5.2.2 can go unrecognized. Write $Z_{75}$ for this operational tree. A separate experiment stops on reaching three occurrences or 100 such plies, with no claims based on an intended next move.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}rrrcr@{}}
\toprule
Thresholds & Games $m$ & Mean plies & $\lten\est_m$ & $\est_m$ & Seconds\\
\midrule
Fivefold, 75 & 50,000,000 &357.496&1345.90516&$8.03823\times10^{1345}$&623.6\\
Threefold, 50 & 10,000,000 &341.076&1070.31374&$2.05939\times10^{1070}$&272.1\\
\bottomrule
\end{tabular*}
\end{center}
For $Y_i=\sum_j\lten c_j(g_i)$ and $a=\max_iY_i$, the program uses
$\lten\est_m=a+\lten\bigl(\sum_i10^{Y_i-a}\bigr)-\lten m$.
In the primary run $Y$ had mean 443.03, median 453.28, quartiles 368.42 and 534.54, and correlation 0.9833 with game length.
\begin{center}
\includegraphics[width=.92\linewidth]{running.pdf}
\end{center}
\smallnote{\noindent\textbf{Figure 1.} Each curve uses a single growing sample. The primary log of the mean was 1143.64 at one million, 1237.02 at ten million, 1329.45 at twenty million and 1329.15 at forty million. The last upward jump came at game 48,088,785.}

\lead{The largest weight.}That game ended in a 75-move draw on ply 1,152 with $Y=1353.60413$. All other games together supplied only $1.398\times10^{-17}$ of the sum. Removing it lowers $\lten\est_{m-1}$ to 1329.05. For the 50 disjoint batches of a million games, $\lten\est$ ranged from 1103.77 to 1347.60 with median 1171.69. The primary endings were 7,735,399 mates, 3,266,358 stalemates, 32,985,658 material draws, 10,042 repetitions and 6,002,543 draws by the 75-move rule. The times above include output and some concurrent work.

\page{A lower bound}
\sect{A family of chess games ending in mate}
\lead{Theorem.}With the automatic fivefold and 75-move rules and no optional claims, more than
\begin{equation}\label{eq:lower}
                B_*=\frac{6^{7102}}{2^{48}}>10^{5511}
\end{equation}
distinct games from the initial position end in checkmate on ply 7,183. This also holds with the full dead-position rule.

\lead{Proof.}The players cooperate to clear both back ranks. They will then use the rooks to generate many choices, spacing pawn moves so as to reset the count of quiet plies. In algebraic notation play
\begin{center}
\begin{tabular}{@{}rll@{\hspace{26pt}}rll@{\hspace{26pt}}rll@{}}
1.&e3&e6&5.&Nxe7&Nxe2&9.&Nxc8&Nxc1\\
2.&Nc3&Nc6&6.&Nxg8&Nxg1&10.&Rxc1&Rxc8\\
3.&Nd5&Nd4&7.&Qe2&Qe7&11.&Ke2&Ke7\\
4.&Be2&Be7&8.&Nxe7&Nxe2&&&
\end{tabular}
\end{center}
White now has Ke2, Rc1, Rh1 and eight pawns. Only the e-pawn has moved, to e3. Black has the reflected position across the middle ranks. Two quiet plies have elapsed since the last capture.

Keep the kings fixed. Confine each side's left rook to files a--d and its right rook to files e--h on its own back rank. At each designated rook ply there are six choices within the family. Either rook may go to any of the three other squares of its half-rank.

\sub{A schedule of 48 pawn plies}
First, working from file a through file h, advance the white pawn to rank 4 and the black pawn to rank 5. Alternate White and Black on each file, moving just one square at a time. This takes 30 pawn plies, since the e-pawns have already advanced once.

For the last 18 pawn plies read each row in turn, from left to right. Within a pair, White goes first. The captures let the two advancing pawns pass each other.
\begin{center}
\begin{tabular*}{.93\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Capture pair & First advance pair & Second advance pair\\
\midrule
a4$\times$b5, a5$\times$b4 & b5--b6, b4--b3 & b6--b7, b3--b2\\
d4$\times$c5, d5$\times$c4 & c5--c6, c4--c3 & c6--c7, c3--c2\\
f4$\times$g5, f5$\times$g4 & g5--g6, g4--g3 & g6--g7, g3--g2\\
\bottomrule
\end{tabular*}
\end{center}
No rook can check the opposite king. On file e its own king intervenes. The only pawns entering the opposite half do so on b, c and g, where they cannot attack the kings on e2 or e7. Attacks on rooks do not restrict these choices.

\lead{Insert the rook moves.}Immediately before the first pawn ply insert 146 rook plies. Before each of the other 47 insert 148. All blocks have even length. Each ends with the count of quiet plies at 148. A pawn move then resets it. Pawn layouts never recur across blocks, since captures reduce material and all other pawn steps advance a pawn. The two king moves distinguish the first block from earlier positions with its pawn layout. It remains to avoid a fifth occurrence within each block.

\page{A lower bound}
\sect{Controlling fivefold repetition}
Count a fraction of the $6^b$ words of a block of $b$ rook plies by giving the six choices equal probabilities. Generate the entire word before testing it. Castling rights are gone and there is no en passant. Within the block, equality of positions means equality of the four rook locations and the side to move.

For one player the state belongs to $\{1,2,3,4\}^2$. A step changes one uniformly chosen coordinate to a uniformly chosen different value. The one-coordinate transition matrix $K=(J-I)/3$, with $J$ all ones, has eigenvalues $1,-1/3$ of multiplicities $1,3$. The two-coordinate transition matrix $(K\otimes I+I\otimes K)/2$ therefore has eigenvalues $1,1/3,-1/3$ of multiplicities $1,6,9$. Symmetry makes the diagonal entries of its $t$th power equal. Dividing the trace by 16 gives the return probability
\[
 p_t=\frac{1+6(1/3)^t+9(-1/3)^t}{16}.
\]
A gap of $2t$ plies gives each player $t$ steps, with the two players' walks independent. The full return probability is $p_t^2$. In particular
\[
 p_1=0,\qquad p_2^2=1/36,\qquad p_t^2\le(2/27)^2<1/180\quad(t\ge3).
\]
Indeed for odd $t$ one has $p_t<1/16$ and the largest even case for $t\ge3$ is $t=4$.

For five specified times with gaps $2t_1,\ldots,2t_4$, the probability of equality at all five is $\prod_j p_{t_j}^2$ by the Markov property. Intermediate visits are allowed. There are at most 149 choices of the earliest specified time, including time zero. Suppose exactly $r$ gaps have $t_j=2$. Choose these in $\binom4r$ ways. The other $4-r$ entries are at least three. Even allowing any positive entries with sum at most 74 gives only $\binom{74}{4-r}$ choices, by recording partial sums. Thus
\[
 \Pr(\text{some fivefold repetition})
 \le149\sum_{r=0}^4\binom4r\binom{74}{4-r}
          \frac{1}{36^r180^{4-r}}
 =\frac{430592269}{1049760000}<\frac12 .
\]
This bound holds from every starting arrangement. Each surviving prefix therefore has more than $6^b/2$ admissible continuations through a block of length $b$.

\sub{One finish for each surviving history}
White now has pawns on b7, c7, e4, g7 and h4. Black has their reflections. In eight plies put the rooks on their own corners. Each side moves its left rook twice, then its right rook twice, choosing the first intermediate file in alphabetical order different from both start and target. A return needs at least four plies, so eight cannot produce a fifth visit on this fresh layout. Finish with
\[
                 \text{c8=Q}\qquad \text{Rf8}\qquad\text{gxf8=Q\#}.
\]
The queen on c8 protects f8 and covers d7 and e6. The new queen checks e7 and covers d6, f6 and f7. The back rank is covered and the rook on a8 is blocked by the queen on c8. The mate continuation rules out any earlier dead position. The length is $22+7102+48+8+3=7183$. Distinct rook words give distinct games, giving more than $6^{146+47\cdot148}/2^{48}=B_*$ games. For the decimal bound, $7102=9\cdot789+1$, $6^9>1.007\cdot10^7$ and $(1.007)^{110}>2$ by the first three binomial terms. Thus $B_*>6\cdot2^7\cdot10^{5523}/2^{48}>10^{5511}$.\done

\page{Importance sampling}
\sect{Which leaves does the estimator see?}
Let $U$ give each of the $Z$ terminal histories equal probability. The likelihood ratio, relative entropy in nats, and relative variance of a single draw are
\begin{equation}\label{eq:change}
 R=\frac{U}{P}=\frac XZ,\qquad L=D(U\Vert P)=\E_U\log R,\qquad
 v=\frac{\Var_P X}{Z^2}=\E_U R-1.
\end{equation}
Here $\log$ denotes the natural logarithm. The last identity follows from $\E_P R^2=\E_U R$. Theorem 1.1 of Chatterjee and Diaconis \cite{CD}, applied with integrand 1, relates the accuracy of $\est_m/Z$ to the tails of $\log R$ under $U$. When $\log R$ concentrates about $L$, the characteristic sample size is on the scale of $\exp L$. The arithmetic and logarithmic moments in \eqref{eq:change} can give quite different scales.

\sub{Connect Four admits a retrospective guarantee}
For the first 36 plies at most seven columns are available. At plies 37 through 42 there are at most six down to one empty cells respectively. Hence, even allowing earlier stops,
\[
 X\le7^{36}6!,\qquad R\le B=\frac{7^{36}6!}{Z_4}=22{,}920.37\ldots .
\]
It follows that $L\le\log B<10.040$, and $v\le B-1$. The relative standard deviation of a single $10^8$-game mean is at most $\sqrt{(B-1)/10^8}<1.514\%$. This bound uses the exact count and no fitted distribution.

There is also a direct way to sample $U$ using \eqref{eq:capacity}. Choose a height vector of total $7\le n\le42$ with probability proportional to $n!/\prod h_i!$ across all such vectors. Shuffle its multiset of column indices uniformly. Accept precisely if the resulting sequence ends at its first terminal ply. Every proposed tableau has probability $1/\sum_{n=7}^{42}T_n$, proving uniformity upon acceptance. The acceptance probability is $Z_4/\sum_{n=7}^{42}T_n\simeq0.0020494$. A separate run took 121,953,436 proposals to obtain 250,000 leaves in 143.9 seconds. Sample means of $\log R$ and $R-1$ gave
\[
 \widehat L=6.5196\quad(\mathrm{SE}\ 0.0041),\qquad
 \widehat v=2612.3\quad(\mathrm{SE}\ 8.1).
\]
Thus $\exp(\widehat L)\simeq678$ and the predicted relative standard deviation at $10^8$ trials is $0.511\%$. The latter measures precision at that sample size. The former needs the tail qualification above.

\sub{Chess gives a deterministic discrepancy}
The logarithm $\lten B_*=5511.980740\ldots$ exceeds the primary $\lten\est_m$ by $4166.0755\ldots$. Let $M$ be the largest observed weight, with $\lten M=1353.604130\ldots$. Even the entire weight range explored has tiny mass under uniform leaves, since
\begin{equation}\label{eq:coverage}
 U\{X\le M\}=\frac{\E_P[X\,\mathbf 1_{\{X\le M\}}]}{Z_{75}}
            \le \frac{M}{B_*}<10^{-4158}.
\end{equation}
This counts every leaf below the cutoff, including all those never sampled. The inequality proves a shortfall for this run independently of any assumption about the shape of the tail.

\page{Interpreting the experiment}
\sect{What can be inferred about chess?}
\sub{Population and sample}
One implication of \eqref{eq:coverage} is a one-sided statistical bound for $L$. It is useful to distinguish the probabilistic step from the deterministic counting argument. In a fixed-size independent sample let $M$ be the random maximum, $A=\{g:X(g)>M\}$, $q=P(A)$ and $u=U(A)$. Then for $0<b<1$,
\[
 \Pr\{q>b\}\le(1-b)^m.
\]
Indeed $q>b$ implies that every observation falls strictly below the lower $(1-b)$-quantile. The inequality allows atoms. Set $b=1-0.05^{1/m}$. For $m=50{,}000{,}000$ this gives a 95\% upper confidence bound of $5.992\times10^{-8}$ for $q$, rounded upwards.

For the observed run $u>1-10^{-4158}$. Applying the log-sum inequality separately to $A$ and its complement and using Cauchy--Schwarz on $A$ gives
\[
 L\ge u\log\frac{u}{q}+(1-u)\log\frac{1-u}{1-q},
 \qquad v+1=\E_P R^2\ge\frac{u^2}{q}.
\]
For $u>q$ both bounds increase with $u$ and decrease with $q$. Substituting the limits gives simultaneous 95\% lower confidence bounds of $16.63$ nats for $L$ and $1.66\times10^7$ for $v$, under the ideal fixed-size sampling model. These weak one-sided bounds do not locate the sample size needed for reliable estimation. The confidence statement presupposes a sample size chosen independently of the observations. The deterministic discrepancy in \eqref{eq:coverage} has no such requirement.

The empirical effective sample size $(\sum X_i)^2/\sum X_i^2$ was $1+2.795\times10^{-17}$ in the primary experiment and $1.01825$ in the second. With the usual sample variance $s^2$, the primary $s^2/\est_m^2$ rounds to $5.00\times10^7$, almost the largest possible value $m$. A plug-in entropy based on normalized observed weights $w_i=X_i/\sum_jX_j$ is $\sum_i w_i\log(mw_i)\le\log m$. Even one overwhelming observation can only drive it to this ceiling.

\sub{Historical scales}
Shannon's $10^{120}$ \cite{Shannon} comes from about 40 move pairs with roughly $10^3$ options per pair in a model motivated by master play. The primary sample mean exceeds that scale by a factor of about $8.04\times10^{1225}$. At the other extreme, the estimate $10^{10^{50}}$ attributed to Hardy in \cite[p.~1]{YY} exceeds a crude upper bound for this modern tree. There are at most $16\cdot6$ pawn moves and 30 captures. Thus at most 126 clock resets allow at most $127\cdot150=19{,}050$ plies. Each side has at most 16 pieces with at most 27 moves apiece, so $Z_{75}\le432^{19050}<10^{50206}$.

Mount \cite{Mount} studies path products for games of at most 100 plies. Labelle \cite{Labelle} reports a much larger Monte Carlo scale of $10^{29241}$ using a restricted plan of 17,677 plies. The smaller bound in \eqref{eq:lower} serves a different purpose. It proves the failure of the observed estimate by an explicit count, without relying on a second simulation.

\page{Verification}
\sect{Checks, data and reproducibility}
\sub{The integer calculation}
Both C++ programs visited 5,039,891,952 balanced multisets. The largest layer had 553,670,712 at ply 36. For the first program, number the words starting at 0 by length, number of ones and binary code. Let $F(k,n,o,t)$ count multisets of $k$ words with total length $n$ and $o$ ones using types below $t$. If type $t$ has length $h_t$ and $w_t$ ones, splitting by its presence gives
\[
 F(k,n,o,t+1)=F(k,n,o,t)+F(k-1,n-h_t,o-w_t,t+1).
\]
Start with $F(0,0,0,t)=1$ and zero for impossible parameters. Iteratively skipping the classes with smaller largest type gives a dense array index. The second program groups types by the two color counts and releases each predecessor array after its last use.

The first program stores $H$ in 64 bits with a checked extra byte when needed, leaving the final layer unstored. The second checks $D$ for fit in 64 or 96 bits. Both use 128-bit history accumulators. Indeed $7!\sum_{n=0}^{42}T_n<2^{118}$ bounds even the sums with temporary labels. The two completed runs took 609.464 and 600.232 seconds respectively on nine OpenMP threads (GCC 14.2, virtual AMD EPYC 9V74). A preliminary run exhausted memory and was discarded.

The two programs agree on all 43 layers for $S_n,E_n,W_n$ (setting $W_0=0$), draws, balanced multisets, reachable line-free boards and histories avoiding only vertical wins. They share the tableau argument. A separate calculation indexed physical boards and tested wins directly on all layers of $7\times3$ and $6\times4$, and through ply 13 of $7\times6$. The reachable line-free board counts agree at each ply with the difference between the \emph{states (total)} and \emph{states (terminal)} columns in B\"ock's table \cite{Boeck}. The latter column counts terminal wins, leaving 713,298,878 drawn boards at ply 42. That check cannot verify history multiplicities.

\sub{The simulations}
The chess code uses \texttt{std::mt19937\_64} with multiply-high rejection for bounded choices. Game $i$ (starting at 1) belongs to the stream seeded by $10^9 r+\lfloor(i-1)/1000\rfloor$ for $r=75$ or $50$, with successive games within each stream. These pseudorandom streams model independent trials. Repetition checks verify piece placement after a hash match. Perft counts from the initial position at depth 6 and Kiwipete at depth 4 were 119,060,324 and 4,085,603. A separate replay with \texttt{python-chess} \cite{Python} checked moves, branching factors and endpoints in 2,000 games covering 711,231 plies. A Tic-Tac-Toe control gave 255,168 by enumeration and $254{,}934.4$ (SE 129.2) by \eqref{eq:yy} in $10^6$ games.

The directory \texttt{anc/} contains the layer and batch tables, selected chess traces, a 7,183-ply example and Python checks. From the source root, \texttt{python3 anc/verify.py} checks the saved data, repeats the $7\times2$ enumeration and recomputes the leading products as integers. If $x_1\ge\cdots\ge x_4$ are the reported top four weights and $s$ is their sum, then $s\le m\est_m\le s+(m-4)x_4$. The endpoints agree to the displayed precision after division by $m$, conditional on the reported ranks and move counts.

\smallnote{\noindent\textbf{Full programs.} The separate archive \texttt{Game\_Trees\_Code.zip} for \href{https://ayong.web.illinois.edu/}{Alexander Yong's website} contains the C++ programs, build instructions and checksums. The 660 MB of individual chess records can be regenerated from the seeds.}

\page{Sources and attribution}
\sect{Provenance and scope of review}
Alexander Yong posed the enumeration and sampling questions, specified the chess conventions, suggested investigating inclusion--exclusion using the 2019 tableau model, and requested checks of the computations. The starting model and the numerical estimates in the 2019 preprint are due to Alexander Yong and David Yong \cite{YY}.

OpenAI Codex in ChatGPT developed the arguments in this note, wrote and ran the enumeration, simulation and verification programs, searched for related work, prepared the figure and drafted the text. Additional Codex agents reviewed the calculations and the exposition. The agreement of programs developed in the same AI-assisted project provides internal checks. It does not establish independent replication. No proof-assistant formalization or independent human verification of all arguments, code or numerical results is claimed. Reports of corrections, external reproductions and relevant earlier counts are welcome.

\medskip
\begingroup\small
\renewcommand{\refname}{\color{ink}References}

\endgroup
\end{document}